\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,geometry,hyperref,fancyhdr}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={P-recursiveness of Stieltjes coefficients for polygamma functions on arithmetic progressions}}
\newcommand{\Q}{\mathbb Q}\newcommand{\eps}{\varepsilon}
\newcommand{\rem}{\operatorname{rem}}\newcommand{\D}{\mathcal D}
\newcommand{\X}{\mathcal X}\newcommand{\Y}{\mathcal Y}
\newcommand{\sg}{\operatorname{sgn}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\numberwithin{equation}{section}
\title{P-recursiveness of Stieltjes coefficients for polygamma functions on arithmetic progressions}
\author{Sultan Zhanakhmetov}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
We classify the partial numerators of the Stieltjes fractions obtained by differentiating the Stirling remainder. For every integer order $r\ge2$ and every infinite arithmetic progression of indices, the resulting sequence is P-recursive if and only if $r=2$ or $3$. These two cases correspond to the trigamma function $\psi'$ and the tetragamma function $\psi''$, whose coefficients admit rational formulas on each parity class. For $r\ge4$ we construct a coprime pair of polynomials by reducing a Gram matrix at large primes. A formal arc through the resulting limiting point produces asymptotic expansions with unbounded logarithmic degrees. A single linear recurrence with polynomial coefficients would impose a uniform bound on these degrees. The sign lemma uses a finite exact computation.
\end{abstract}
\section{Introduction}
A sequence is P-recursive if, from some index onwards, it satisfies a nonzero homogeneous linear recurrence with polynomial coefficients in the index. Equivalently its ordinary generating series is D-finite \cite{stanley}. We study this property for the coefficients of a family of continued fractions. The index of the sequence is the depth in the fraction, while the order of differentiation stays fixed.
Put $\Omega(z)=\log\Gamma(z)-(z-1/2)\log z+z-\tfrac12\log(2\pi)$ and define the coefficients by formal expansion at infinity,
\[
G_r(z)=(-1)^rz^r\Omega^{(r)}(z)=
\cfrac{r!/12}{z+\cfrac{a_1^{(r)}}{z+\cfrac{a_2^{(r)}}{z+\ddots}}}.
\]
The equality specifies a formal Laurent expansion, so convergence of the fraction is not needed. For background on the associated polygamma fractions see Bowman and Shenton \cite{bs} and Bonan-Hamada and Jones \cite{bj}.

\begin{theorem}\label{main}
Fix integers $r\ge2$, $h\ge1$ and $e\in\mathbb Z$. There exist $s\ge0$ and polynomials $p_0,\ldots,p_s\in\mathbb C[j]$, not all zero, such that
\[
\sum_{i=0}^s p_i(j)a^{(r)}_{h(j+i)+e}=0
\quad\text{for every sufficiently large integer }j
\]
if and only if $r\in\{2,3\}$.
\end{theorem}
\noindent\textbf{Computational part of the proof.}
The proof includes exact rational tests for the 298 integers $3\le q=r-1\le300$ in Lemma~\ref{sign}. Appendix~\ref{certificate} specifies the complete finite procedure. The remaining range $q\ge301$ is handled by inequalities uniform in $q$. No sampling of primes or of progression steps enters the proof.

In particular, neither a rational function of the index nor a rational ratio between consecutive terms can describe the tail of any one of these progressions for $r\ge4$. The theorem makes no claim about arbitrary closed forms or the arithmetic nature of individual values of the zeta function.

\subsection{Normalization and related work}
Write $\psi_j=(d/dz)^{j+1}\log\Gamma(z)$. For $j=r-1$ the elementary part subtracted from $\psi_{r-1}$ in $\Omega^{(r)}$ is
\[
(-1)^r z^{1-r}\left((r-2)!+\frac{(r-1)!}{2z}\right).
\]
Comparing with \cite[(1.7b)--(1.8)]{bj} gives $G_r=(2\pi)^{r-1}z\,g(r,z)$. Denote their numerators by $b_i^{(r)}$. Applying the successive equivalence factors $1/z,z,1/z,z,\ldots$ to the alternating denominators $z^2,1,z^2,1,\ldots$ yields denominators $z$ throughout. Each pair of neighboring factors has product one. Thus
\[
(2\pi)^{r-1}b_1^{(r)}=r!/12,\qquad a_n^{(r)}=b_{n+1}^{(r)}\quad(n\ge1).
\]
The asymptotic $a_n^{(r)}\sim n^2/16$ follows from \cite[Theorem 3.1]{bj} for every fixed $r$. The two exceptional orders have the same leading asymptotic as the higher orders.

The even moments in Section~\ref{matrix} for $r=2,3$ are $B_{2j+2}$ and $(2j+3)B_{2j+2}$ respectively. Explicit Hankel determinant formulas for precisely these two sequences appear in \cite[(1.8), (6.9)]{djshift}. Related work of Dilcher and Jiu \cite{dj,dj2} develops the connection between Bernoulli polynomials, orthogonal polynomials and continued fractions. For explicit continued fractions involving the Hurwitz zeta function see also \cite{gmt}. Nonlinear difference equations for orthogonal polynomial recurrence coefficients occur in many settings \cite{va}. Such equations are compatible with the absence of a linear recurrence in Theorem~\ref{main}.

Flajolet, Gerhold and Salvy \cite{fgs} use restrictions on singular expansions of D-finite functions to exclude holonomicity. Garrabrant and Pak \cite[Lemma 2]{gp} show that the parity sequence of any P-recursive integer sequence omits at least one finite binary word as a contiguous block. For the fraction associated with Euler's constant, \cite{euler} uses congruences at shifts proportional to $p-1$ to force a constant-coefficient recurrence from a polynomial one. The proof here does not invoke that criterion. We use varying primes to obtain a single point on an algebraic set. Higher coefficients along a formal arc through that point replace the need to compare higher digits at different primes.

\subsection{Outline}
We first encode the shift $z\mapsto z+1$ by a polynomial matrix. The local sign lemma guarantees that two consecutive eliminations in a Gram matrix have nonzero leading pivots. Near an index linear in $p$ the scaled matrix then has two equal rows modulo $p$. Their entries determine two coprime monic polynomials. A two-step map on these polynomials is the identity to order zero and has an explicit first variation of size $1/j$ after $2j$ steps. Summation creates powers of $\log j$. We prove that arbitrarily high powers occur and then use a finite-difference operator to contradict this conclusion.

\section{Moments and the matrix shift}\label{matrix}

Write $q=r-1$, $c=(q-1)!$, $I(X^i)=B_i$, $B_1=-1/2$, and $L(f)=I((X^rf)^{(q-1)})$. The Stirling expansion gives $L(X^i)=(i+r)!B_{i+2}/(i+2)!$. To see the normalization, the term of index $i$ in the Stirling remainder is $B_{i+2}z^{-i-1}/((i+1)(i+2))$. Differentiating multiplies the coefficient by $(-1)^r(i+r)!/i!$ before the prefactor in $G_r$ is applied.
The moments are those on $X=\mathrm i t$ of the equal symmetrization of
$(2\pi t)^r\sum_{b\ge1}b^{r-1}e^{-2\pi bt}\,dt/\pi$ on $t>0$, by Euler's formula for even zeta values. In fact integration of $t^{2j}$ on the positive half-line gives $2(2j+r)!\zeta(2j+2)/(2\pi)^{2j+2}$. Multiplication by $(-1)^j$ gives the desired signed moment. The real symmetric measure has infinite support, so its Gram matrices are positive definite. Passing from $t$ to $\mathrm i t$ multiplies a monic polynomial of degree $n$ by $\mathrm i^n$ in the corresponding change of variables. Hence the monic orthogonal polynomials $P_n$ exist and $h_n=L(P_n^2)$ has sign $(-1)^n$. Symmetry and orthogonality give $P_{n+1}=zP_n+a_nP_{n-1}$, $a_n=-h_n/h_{n-1}>0$. The polynomials $Q_n=L_X((P_n(z)-P_n(X))/(z-X))$ obey the same recurrence with $Q_0=0,Q_1=h_0$, and $P_nG_r-Q_n$ starts with $h_n z^{-n-1}$. Indeed
\[
 P_n(z)G_r(z)-Q_n(z)=L_X\!\left(\frac{P_n(X)}{z-X}\right)
\]
has its first $n$ coefficients zero by orthogonality and $L(X^nP_n)=h_n$. Thus $Q_n/P_n$ are the required convergents by their recurrence and increasing order of contact.

Let $w=z(z+1)$, $t=1+2z$, $J=z^r$, $C=(z+1)^r$. Differentiating $\Omega(z+1)-\Omega(z)=1-(z+1/2)\log(1+1/z)$ gives $JG_r(z+1)=CG_r(z)+B$, where
$B=(r-1)!(z+1/2)(J-C)-rc(J(z+1)-Cz)$. Set
\[
U_n=\begin{pmatrix}P_n&-Q_n\\P_{n-1}&-Q_{n-1}\end{pmatrix},\quad
M_n=U_n(z+1)\begin{pmatrix}C&B\\0&J\end{pmatrix}U_n(z)^{-1}
=\begin{pmatrix}x&b\\l&y\end{pmatrix}.
\]
Since $\det U_n=h_{n-1}$, direct multiplication with primes denoting the next index gives
\begin{equation}
xy-bl=w^r,\quad l'=b/a_n,\quad x'=y+(1+z)l',\quad y'=x-zl',\quad
b'=(1+z)x+a_nl-zx'.\label{step}
\end{equation}
For clarity, let $E_j=P_jG_r-Q_j$. Replacing the second column of $U_n$ by the remainders amounts to right multiplication by $\left(\begin{smallmatrix}1&G_r\\0&1\end{smallmatrix}\right)$. The middle matrix then becomes diagonal by the shift identity. With a superscript $+$ denoting evaluation at $z+1$, we find
\[
h_{n-1}x=C P_n^+E_{n-1}-J E_n^+P_{n-1},\qquad
h_{n-1}b=J E_n^+P_n-C P_n^+E_n.
\]
Parity gives $P_j=z^j(1+O(z^{-2}))$ and $E_j=h_jz^{-j-1}(1+O(z^{-2}))$. In the second identity the two products, divided by $h_n$, are respectively
\[
z^{r-1}-(n+1)z^{r-2}+O(z^{r-3}),\qquad
z^{r-1}+(n+r)z^{r-2}+O(z^{r-3}).
\]
Consequently $x=z^r+(n+r)z^{r-1}+\cdots$, $b=(2n+r+1)a_nz^{r-2}+\cdots$ and $l=(2n+r-1)z^{r-2}+\cdots$ by \eqref{step} and $l_1=-B/h_0$. At $n=1$ we have $x_1=J+(1+z)l_1$, $y_1=C-zl_1$ and $b_1=(1+z)C-zx_1$. These verify the reflection $z\mapsto-1-z$ sending $(x,y,l,b)$ to $(-1)^r(y,x,l,b)$. Equation \eqref{step} preserves it. Since $z^2=w-z$, each polynomial is uniquely of the form $f(w)+zg(w)$. Invariant polynomials belong to the ring in $w$, and anti-invariants are $t$ times such polynomials. Put $k=n+r/2$.

\paragraph{Even case $r=2m+2$, $d=m$.}
We have $x=X+z(X-Y)$, $y=Y-z(X-Y)$ with $X,Y,l,b$ polynomials in $w$. Then
\[
XY-w(X-Y)^2-bl=w^r,\qquad X'=Y+l',\quad Y'=X.
\]
Here $X,Y$ begin with $w^{d+1}+Aw^d,w^{d+1}+Hw^d$ respectively, where $A=k(k+1)/2$, $H=k(k-1)/2$. Indeed the difference of the second coefficients is $k$ and the determinant gives their sum $k^2$.

\paragraph{Odd case $r=2m+1$, $d=m-1$.}
Write $x=tU+V$, $y=tU-V$, $l=t\ell$, $b=t\mathfrak b$, with polynomials in $w$. Then
\[
t^2U^2-V^2-t^2\ell\mathfrak b=w^r,\quad
\ell'=\mathfrak b/a_n,\quad U'=U+\ell'/2,\quad V'=-V+t^2\ell'/2 .
\]
Here $U=\tfrac12 w^m+h_*w^d+\cdots$, $V=kw^m+vw^d+\cdots$,
$h_*=(k^2-1/4)/4$ by the coefficient of $w^{2m}$. Also $V(-1/4)=(-1)^n2^{-r}$ by $x_1(-1/2)=-2^{-r}$ and \eqref{step}. Set $\sigma=(-1)^{n+d}$, $v_*=k/4+\sigma/8$, $A=h_*+v_*$, $H=h_*-v_*$.

At $d=0$ these leading data fix the polynomials (in the odd case $v=v_*$). In the even case $l=2k-1$, $b=(2k+1)a_n$, while in the odd case $\ell=k-1/2$, $\mathfrak b=(k+1/2)a_n$. The constant term of the determinant gives
\[
a_n^{(2)}=\frac{n(n+1)^2(n+2)}{4(2n+1)(2n+3)},\quad
a_{2i-1}^{(3)}=\frac{i^2(i+1)}{2(2i+1)},\quad
a_{2i}^{(3)}=\frac{i(i+1)^2}{2(2i+1)}.
\]
A shift by two therefore gives a rational ratio on each parity and the two interlaced rational sequences are P-recursive (their shifts span a finite-dimensional space over $\mathbb C(n)$). Henceforth $d\ge1$.

\section{The local sign lemma}
With $I_c(t^i)=B_i(1/2)$, let $\D(f)=I_c(f^{(q-1)})$ and
\[
C_q(z)=\sum_{j\ge0}\binom{q-1+j}j B_j(1/2)z^j,\quad
V_j=[z^j]C_q^{-1},\qquad \pi_q(t)=\sum_{j=0}^q V_jt^{q-j}.
\]
Convolution gives $\D(t^i\pi_q)=0$ for $i<q$, since $\D(t^{q-1+j})=c[z^j]C_q$. Put $K=\D(\pi_q^2)$ for odd $q$ and $K=\D(t\pi_q^2)$ for even $q$. For odd $q$ we may replace one factor $\pi_q$ by $t^q$ by orthogonality. For even $q$ we may replace $t\pi_q$ by $t^{q+1}$ since their difference has degree at most $q-1$. Completing the inverse-series convolution at index $q+1$ or $q+2$ respectively yields
\[
K=-cV_{2m+2}.
\]
In the second case the extra omitted coefficient $V_{q+1}$ vanishes by parity.

\begin{lemma}\label{sign}For every $q\ge3$, $\sg K=(-1)^{m+1}$ and $\pi_q(1/2)\ne0$. In particular $h_m-K$ is nonzero.\end{lemma}
\paragraph{Proof.} The last assertion follows from $\sg h_m=(-1)^m$.

For odd $q$, von Staudt--Clausen shows $2^{2j}B_{2j}(1/2)$ is a 2-adic unit. Thus $C_q(2z)$ reduces to the even part of $(1-z)^{-q}$, namely $(1-z)^{-q-1}$ in characteristic two. Summing its inverse coefficients through degree $q$ gives $2^q\pi_q(1/2)\equiv1\bmod 2$.
For $3\le q\le300$ the following exact finite test has zero failures. The full procedure appears in Appendix~\ref{certificate}. Compute $B_0=1$, $B_j=-\sum_{i<j}\binom{j+1}iB_i/(j+1)$ through $302$. Starting at $v_0=1$, form
\[
v_s=-\sum_{j=1}^s\binom{q-1+2j}{2j}(2^{1-2j}-1)B_{2j}v_{s-j}\quad(1\le s\le m+1).
\]
Test $(-1)^{m+1}v_{m+1}<0$ and for even $q$ also $(-1)^m\sum_{j=0}^m 2^{2j-q}v_j<0$.

For $q\ge301$, put $x=-q^2z^2/(2\pi)^2$. Euler's formula gives $C_q=\sum a_j^*x^j$ with $a_j^*=b_jW_j$, $W_j=\prod_{i=0}^{2j-1}(1+i/q)$, $b_0=1$, $b_j=2\sum_{i\ge1}(-1)^{i-1}i^{-2j}$ for $j>0$. We need $[x^n]E/C_q<0$ with $n=m+1,E=1$, and for even $q$ also $n=m,E=(1+\pi^2x/q^2)^{-1}$ by evaluation at $1/2$.
Indeed $[z^{2m}](C_q(z)(1-z^2/4))^{-1}=\pi_q(1/2)$ for even $q$, and the sign on passing from $z^{2n}$ to $x^n$ is $(-1)^n$. Here all series are formal. We use a norm only for the truncated series, its inverse and the auxiliary convergent series below.
Let $h=\lfloor n/2\rfloor$, $T=\sum_{j=0}^h a_j^*x^j$, $U=1/T$. In the expansion of $(T+(C_q-T))^{-1}$ the terms with two or more tail factors start in degree $2(h+1)>n$. Hence
\[
[x^n]E/C_q=[x^n]EU-\sum_{j=0}^{n-h-1}a_{n-j}^*[x^j]EU^2 .
\]
For $\|f\|=\sum |f_j|2^{-j}$ and $G=\sum b_jx^j=\pi\sqrt{x}/\sin(\pi\sqrt{x})$ we have $\|1/G\|<2.1$ from the sine series with $\pi^2/2<5$. Since $2h-1\le q/2$, the arithmetic-geometric mean inequality gives $2^{-j}W_j\le(4/5)^j$ for $j\le h$. Indeed $2^{-j}W_j\le ((1+(2j-1)/(2q))^2/2)^j\le(25/32)^j$. Also $1\le b_j\le2$ by the alternating series bound. The first fifty products decrease in $q$, the rest of $T$ is bounded by a geometric tail and the tail of $G$ beyond degree 50 contributes at most $2^{1-50}$. Thus
\[
\|T-G\|\le2\sum_{j=1}^{50}(W_j(301)-1)2^{-j}
+10(4/5)^{51}+2^{1-50}<0.08 .
\]
The inverse series bound gives $\|U\|<2.1/(1-2.1\cdot0.08)<3$ and $T(1/4)\le1+2/3+0.08<2$.
Here the inverse estimate is the geometric bound applied to $T=G(1+G^{-1}(T-G))$ in the weighted absolutely summable series algebra. For $G^{-1}$ one can bound the first ten terms by $\sum_{j=0}^9 5^j/(2j+1)!$ and the tail by $2\cdot5^{10}/21!$.

Let $\rho_j=a_{n-j}^*/a_n^*$ up to $n-h-1$ and zero thereafter. For $2n=q+1+\delta$, $\delta\in\{-1,0,1\}$, in the nonzero range
\[
2^j\rho_j=\frac{b_{n-j}}{b_n}2^{-j}\prod_{i=0}^{2j-1}\frac{2q}{2q+\delta-i}.
\]
The ratio $b_{n-j}/b_n$ differs from 1 by less than $2^{-100}$ since $n-j\ge76$ and $2(1-2^{-2i})\le b_i\le 2$ for $i\ge1$. We give the details of a uniform bound over the three indices.
\begin{enumerate}
\item For $1\le j\le15$ the product is at most $\prod_{i=0}^{2j-1}602/(601-i)$ by taking $\delta=-1$ and then $q=301$. It is at least $602/603$, since only the first factor for $\delta=1$ can be below one. The upper bound minus one, weighted by $2^{-j}$, is less than $1/200$ for each of these fifteen integers by rational multiplication.
\item For $j\ge16$ in the nonzero range, pair the first and last denominator factors, then the second and penultimate, and so on. Their products are smallest at the endpoints. For $\delta=-1$, $j\le q/4-1/2$, so the minimum is at least $(2q-1)(3q/2+1)\ge3q^2$. For $\delta=0,1$ use $j\le(q+1)/4$ to get the same bound. Thus $2^j\rho_j\le2(2/3)^j<1/200$. In the zero tail the weighted error is simply $2^{-j}$.
\end{enumerate}
Together these estimates give $\sup_j2^j|\rho_j-4^{-j}|<1/100$. In particular,
\[
\left|\sum_j\rho_j[x^j]EU^2-E(1/4)U(1/4)^2\right|
\le \|E\|\,\|U\|^2/100 .
\]
The left Riemann sum for $\log(1+x)$ on $[0,1]$ loses at most $\log 2$ in the unscaled sum. Indeed $\sum_{i=0}^{q-1}\log(1+i/q)\ge q(2\log2-1)-\log2$ by comparison with the integral and subtraction of the endpoint difference. Every extra factor beyond $2n=q$ is at least 2. Thus $2^{-n}a_n^*\ge(8/\mathrm e^2)^{q/2}/2>100$ using $\mathrm e<68/25$. Finally $\|E\|<1.001$ and $E(1/4)>0.999$. Since $|[x^n]EU|\le 2^n\|E\|\|U\|$, the first term divided by $a_n^*$ is below $0.031$ in modulus, while the subtracted sum divided by $a_n^*$ exceeds $0.999/4-9\cdot1.001/100>0.15$. This proves the lemma.
\hfill$\square$
\section{Reduction of the Gram matrix}
Fix $r$ before taking sufficiently large primes $p$. All unqualified reductions in this and the next section are modulo $p$, with coefficientwise valuations (Gauss valuations on rational functions). Let $s_0=(-1)^q$, $N=q(p-1)$, $\mathcal H=(X^{p-1}-1)^q$ and $G_0=(L(X^{i+j}))_{i,j<N}$. The prime may exclude the finitely many divisors of numerators and denominators of fixed nonzero rational constants at this level. In particular all coefficients of $\pi_q$ are integral and $K,c$ are units. None of the estimates below assumes that the growing moment matrix has integral entries before multiplication by $p$.

\subsection{The first block and its inverse}
Bernoulli distribution $I(f)=p^{-1}\sum_{a=0}^{p-1} I_t(f(a+pt))$ yields
\[
pL(f)\equiv c\sum_{a=1}^{p-1}[T^{q-1}](a+T)^rf(a+T).
\]
Indeed von Staudt--Clausen allows loss of at most one power of $p$ on integral polynomials, and none below degree $p-1$. To obtain the displayed formula apply distribution to $g=(X^rf)^{(q-1)}$. The term of order $j$ in $g(a+pt)$ has a factor $p^j$, so all positive orders vanish on reduction, including $j\ge p-1$. At $a=0$ the constant term vanishes. At $a\ne0$ the constant term is the displayed derivative. This argument is uniform in the degree of an integral $f$.

The quotient by $\mathcal H$ is the product of the rings $\mathbb F_p[T]/(T^q)$ at $a=1,\ldots,p-1$. In each ring the pairing on $T^i,T^j$ vanishes for $i+j>q-1$ and is $ca^r$ for $i+j=q-1$. By Chinese remaindering $pG_0$ is invertible, with local antidiagonals $ca^r$. Since $X^{p-1}-1=(T^p-T)/(a+T)$ at $X=a+T$ in characteristic $p$, the residue of $f/\mathcal H$ is $s_0[T^{q-1}](a+T)^q f(a+T)$. Consequently the leading coefficient functional on degrees $<N$ is represented by $(s_0-\mathcal H)/(cX)$. For fixed $i$ the functional $[X^i]$ is represented by $-1/(cX^{i+2})$ modulo $\mathcal H$, by summing residues of $f/(X^{i+1}\mathcal H)$ including zero. For the latter calculation, the residue at zero is $s_0[X^i]f$ since $\mathcal H\equiv s_0$ through degree $i$. There is no residue at infinity. Multiplying the sum of residues away from zero by $-s_0$ gives the required pairing. The last column of $(pG_0)^{-1}$ is the coefficient vector of $P_{N-1}/(ph_{N-1})$ because pairing it with $X^j$ gives $\mathbf1_{j=N-1}$. Its top coefficient reduces to $-1/c$, a unit. Reading the last column of $(pG_0)^{-1}$ gives
\[
ph_{N-1}\equiv-c,\qquad P_{N-1}\equiv(\mathcal H-s_0)/X.
\]

\subsection{Mixed columns and the first Schur complement}
Set
\[
\Phi(X)=\prod_{a=1}^{p-1}p^q\pi_q((X-a)/p+1/2).
\]
It is monic of degree $N$, even by pairing $a,p-a$, and reduces to $\mathcal H$. Adjoin $X^i\Phi$ for $0\le i\le m+1$ to the first $N$ monomials. Let $C_i=(L(X^{j+i}\Phi))_{0\le j<N}$. We claim that $C_i=O(p^{1+i})$ uniformly in the row index.

For any polynomial $f$, distribution and the chain rule express the contributions to $L(f)$ as
\[
p^{-q}I_t\left(\frac{d^{q-1}}{dt^{q-1}}[(pt)^rf(pt)]\right)
\quad\text{and}\quad
p^{-q}\D\left((a+p(t-1/2))^rf(a+p(t-1/2))\right)
\]
for zero and nonzero classes, respectively. The translation uses $I_c(g(t))=I_t(g(t+1/2))$.
For $f=X^s\Phi$, $s=i+j$, in a nonzero class the $a$th factor cancels $p^{-q}$ and supplies $\pi_q(t)$. The remaining product is an integral polynomial in $pt$, since at $b\ne a$ the argument is $(a-b)/p+t$ and the prefactor is $p^q$. The terms in $t^v$ for $v<q$ vanish by orthogonality. At $v=q$ the polynomial inside $\D$ has bounded degree $2q$, hence no denominator loss. Each $v>q$ contributes at least $v-1\ge q$ powers of $p$. Thus each such class is $O(p^q)$.

At zero, write $\Phi(X)=\sum_j\phi_j X^j$. The leading prefactor is $p^{r+s-q}=p^{1+s}$. For $s>i$ one denominator loss is harmless. For $s=i$ the term with $\phi_0$ has bounded degree, and all other terms bring at least one extra factor of $p$. Since $q\ge m+2$, this proves the claim also when $i=m+1$.

The projected entries are
\[
B_{ij}=L(X^{i+j}\Phi^2)-C_i^{\mathsf T}G_0^{-1}C_j.
\]
As $G_0^{-1}=p(pG_0)^{-1}$ and $(pG_0)^{-1}$ is integral, the correction is $O(p^{(1+i)+1+(1+j)})=O(p^{3+i+j})$.

\paragraph{Nonzero classes.}
For $s=i+j$ the zero class in $L(X^s\Phi^2)$ contributes $p^{1+s}(L(X^s)+O(p))$. Indeed $\Phi(0)^2\equiv1$, the term of degree one in $\Phi^2$ vanishes, and all higher terms have enough powers of $p$ to absorb a single denominator loss. Put $b_0=r+s$, $d_a=\prod_{1\le b<p,b\ne a}(a-b)$, $T_a=\sum_{1\le b<p,b\ne a}(a-b)^{-1}$ and $H_a^{(j)}=\sum_{b=1}^a b^{-j}$. A nonzero class contributes
\[
p^q d_a^{2q}\D\left(\pi_q^2(a+p(t-1/2))^{b_0}
(1+2qpT_at+p^2(E_a+F_at^2)+O(p^3))\right).
\]
To check the expansion, the two factors at $a$ contribute $p^{2q}$ before multiplying by $p^{-q}$. For each $b\ne a$, writing $D=a-b$, the remaining unsquared factor divided by $D^q$ is
\[
\sum_{j=0}^q V_j (p/D)^j(1+pt/D)^{q-j}.
\]
Only even $j$ occur, so its linear part is $qpt/D$. Thus each other factor expands in $p$ with coefficient of order $j$ of degree at most $j$ and parity $j$ in $t$. The degree bound $2q+j$ inside $\D$ at order $j$ makes the remainder valid even with a one-power loss at large $j$. Use
\[
d_a=\frac{(p-1)!}{a\prod_{b=1}^a(1-p/b)},\quad
T_a=H_{a-1}^{(1)}-H_{p-1-a}^{(1)}\equiv-1/a-pH_a^{(2)}\pmod {p^2},
\]
where pairing $b,p-b$ and summing inverse squares gives $H_{p-1}^{(1)}\equiv0\bmod p^2$.

For even $r$ only the even part survives. The sum divided by $p^qK((p-1)!)^{2q}$ is congruent modulo $p^2$ to
$\sum_a a^{s-2m}(1+2qpH_a^{(1)}-pb_0/(2a))$.
For odd $r$ only the odd part survives. The coefficient of $t$ before multiplication by $\pi_q^2$ is
\[
p(b_0a^{b_0-1}+2qT_aa^{b_0})+
p^2(-\tbinom{b_0}2a^{b_0-2}-qb_0T_aa^{b_0-1})+O(p^3).
\]
Thus with $v=b_0-2q$, the sum divided by $p^{q+1}K((p-1)!)^{2q}$ equals modulo $p^2$
\[
\sum_a\left(va^{v-1}+p\left(2qva^{v-1}H_a^{(1)}-2qa^vH_a^{(2)}
+\tfrac12 b_0(2q+1-b_0)a^{v-2}\right)\right).
\]
Both divisors have valuation $2m+1$. For $s=2m,2m+1$ the reduced sums are $-1,0$ respectively. For $s=2m+2$ they are $p\gamma\bmod p^2$, with $\gamma=(2q+1)/6$ for even $r$ and $(q+1)/2$ for odd $r$. Indeed $\sum a^2\equiv p/6\bmod p^2$ and interchanging sums gives $\sum a^2H_a^{(1)}\equiv1/6$, $\sum a^3H_a^{(2)}\equiv1/4$ modulo $p$, by subtracting the sums of squares and cubes below $b$.

For example, writing $S_j(b)=\sum_{a<b}a^j$, the two harmonic sums are $-\sum_{b=1}^{p-1}S_2(b)/b$ and $-\sum_{b=1}^{p-1}S_3(b)/b^2$ modulo $p$. Substituting $S_2(b)=b(b-1)(2b-1)/6$ and $S_3(b)=b^2(b-1)^2/4$ leaves only their constant terms after division and summation. At $s=2m+2$ the even case therefore gives $1/6+2q/6$ after division by $p$. In the odd case $v=3$, so the result is $3/6+6q/6-2q/4$. The remaining summands at this order contain $\sum a\equiv0$.

\subsection{The second Schur complement}
Denote the projected block with indices $0,\ldots,m$ by $B_0$ and put $E=\operatorname{diag}(1,p,\ldots,p^m)$. Then $B_0=pEWE$, with $W$ integral reducing to the original moment matrix minus $K$ in its last diagonal entry only. Indeed for $i+j<2m$ we divide by $p^{1+i+j}$ and the nonzero classes disappear, since their common prefactor has valuation $2m+1$. Equality $i+j=2m$ occurs only for $i=j=m$ in this block. The first Schur correction still has two spare powers. The leading principal minors of the unmodified matrix are products of the norms $h_i$. Changing its last diagonal entry subtracts $K$ from only the last pivot, since the previous projection uses only the earlier rows and columns. Its successive pivots reduce to $H_i=h_i$ for $i<m$ and $H_m=h_m-K$. These are units at large primes by the sign lemma. In particular $W^{-1}$ is integral. For the column $v=(B_{i,m+1})_{i=0}^m$ coupling to $m+1$, $s=m+1+i$. The zero class has order at least $m+2+i$, and the first Schur correction at least $m+4+i$. For the nonzero classes the possibly smaller order is $2m+1$. When $i<m$ we have $s+1\le2m+1$, and for $i=m$ the vanishing sum at $s=2m+1$ supplies the extra power. Thus $E^{-1}v=O(p^{m+2})$ and
\[
v^{\mathsf T}B_0^{-1}v=p^{-1}(E^{-1}v)^{\mathsf T}W^{-1}(E^{-1}v)=O(p^{2m+3}).
\]
The final diagonal entry starts at $p^{2m+2}\gamma K$ by Wilson's theorem. The zero class here is $O(p^{2m+3})$, and the first Schur correction is $O(p^{2m+5})$. Neither correction changes the leading term. It follows that
\[
 h_{N+m+1}/p^{2m+2}\equiv\gamma K.
\]
For $0\le i\le m$ the determinant of the projected block through index $i$ is $p^{(i+1)^2}$ times the corresponding minor of $W$. Consecutive ratios therefore have exponent $2i+1$. Set $H_{m+1}=\gamma K$, $\alpha_0=h_0/c$, $\alpha_i=-H_i/H_{i-1}$ for $1\le i\le m+1$. Monic changes of basis preserve leading Gram determinants, hence
\begin{equation}
h_{N+i}/p^{2i+1}\equiv H_i,\quad a_{N+i}/p^2\equiv\alpha_i\ (0\le i\le m),\qquad
a_{N+m+1}/p\equiv\alpha_{m+1}.\label{norm}
\end{equation}

\subsection{Orthogonal polynomials near zero and one}
Divide $P_{N+i}=S_i\Phi+R_i$ with $\deg R_i<N$ for $0\le i\le m$. By the scaled orthogonality system $p^{-i}S_i(pu)\equiv P_i(u)$, since only rows below $i$ enter. Explicitly, if $S_i(X)=\sum_{j=0}^i s_jX^j$ then $s_i=1$ and
\[
\sum_{j=0}^i W_{aj}p^{j-i}s_j=0\qquad(0\le a<i).
\]
This is the system after eliminating the first $N$ coordinates. The coefficient matrix of the first $i$ unknowns is invertible over $\mathbb Z_p$. The correction in entry $(m,m)$ never appears. For integral $f$ of degree below $N$, choose integral $g$ of degree $<i$ with $X^i\mid f-\Phi g$, possible since $\Phi(0)$ is a unit. Then
\[
L(fS_i\Phi)=L((f-\Phi g)S_i\Phi)-L(\Phi gR_i).
\]
In the first term write $f-\Phi g=X^i f_1$ with $f_1$ integral. At zero we extract $p^i$ from this factor and $p^i$ from $S_i(pt)$, in addition to $p^{r-q}=p$. Modulo $p$ the remaining product has bounded degree because $f_1(pt)$ and $\Phi(pt)$ reduce to constants. Terms of higher degree have enough additional factors of $p$ for the same loss estimate as before. At nonzero classes the estimate for a single $\Phi$ factor applies because both other factors are integral. Thus the first term has order at least $v_i=\min(2i+1,q)$. The second has order at least $1+v_p(R_i)$ by the mixed columns. The column on the left evaluated at $f=1,X,\ldots,X^{N-1}$ equals $-G_0$ times the coefficient vector of $R_i$ by orthogonality. Applying $-G_0^{-1}$ gives $v_p(R_i)\ge1+\min(v_i,1+v_p(R_i))$, hence $R_i=O(p^{1+v_i})$.
For $i<m$, $2i+1<q$. Dividing by $p^{2i+1}$ leaves only the zero class, giving $s_0h_i[X^i]f$ since $\Phi\equiv s_0$ through fixed low degrees. More precisely $f_1(0)\equiv[X^i]f$ since $\deg g<i$, and $L(X^iP_i)=h_i$. The minus sign from projection cancels that in the coefficient representative. Hence
$R_i/p^{2i+2}\equiv s_0 h_i/(cX^{i+2})\bmod \mathcal H$.
Thus $P_{N+i}(pu)/p^i\equiv P_i(u)$, whereas $S_i(1+pu)\equiv1$ since its lower coefficients are divisible by $p$. As $d_1\equiv-1$ by Wilson's theorem, with $\Pi=\pi_q(u+1/2)$, $\Phi(1+pu)/p^q\equiv s_0\Pi$, we obtain
\[
P_{N+i}(1+pu)\equiv
s_0\left(p^q\Pi+\mathbf1_{i<m}p^{2i+2}h_i/c\right)
\pmod{p^{1+\min(q,2i+2)}}.
\]
For odd $r$ and $i=m-1$ both terms are essential.
\section{A coprime pair independent of the prime}
Use subscripts $i$ on entries of $M_{N+i}(pu)$ and set $\rho_i=P_{N+i}(1+pu)/P_{N+i-1}(1+pu)$. We have $l_0\equiv-1$, $y_0=O(p)$ by matrix multiplication: $P_{N-1}(1)\equiv-s_0$, $pQ_{N-1}(0)\equiv s_0c$, $Q_N(0)=0$. Here $pQ_n$ is integral for $n=N-1,N$ because $P_{N-1},P_N$ are integral and $pL$ preserves integrality. The vanishing of $Q_N(0)$ follows by parity. More explicitly, $pL(X^j)$ vanishes modulo $p$ for $0\le j<N-2$ and is congruent to $s_0c$ at $j=N-2$ by the local sum: if $j+2=b(p-1)$ with $1\le b<q$ the falling product contains $j+2+b$.
For $j=N-2$ the product reduces to $(-1)^{q-1}c$ and the power sum gives a further minus sign. Since $Q_{N-1}(0)=L(P_{N-1}(X)/X)$, only the leading monomial contributes after multiplication by $p$. Finally, writing $z=pu$ and $+$ for the argument $1+z$,
\[
h_{N-1}l_0=-C P_{N-1}^+Q_{N-1}-(B P_{N-1}^+-JQ_{N-1}^+)P_{N-1}.
\]
After multiplication by $p$ the first term reduces to $c$ and the second vanishes. The analogous formula for $y_0$ uses $Q_N,P_N$ with opposite signs and vanishes after multiplication by $p$.
Subtracting $\rho_i$ times the lower row in the definition of $M$ gives
\begin{equation}
x_i-\rho_i l_i=(pu)^r P_{N+i-1}(pu)/P_{N+i-1}(1+pu).\label{row}
\end{equation}
Indeed the second component of the subtracted row of $U_{N+i}(1+pu)$ is $-h_{N+i-1}/P_{N+i-1}(1+pu)$. The lower left entry of $U_{N+i}(pu)^{-1}$ is $-P_{N+i-1}(pu)/h_{N+i-1}$. This gives the positive sign in \eqref{row}. For $1\le i\le m$ the right side has order at least $r-1-i$, and at $i=0$ at least $r$.

For $0\le i<d$, $\rho_i/p^2\equiv-\alpha_i$ by the preceding values. At $i=d$ we have $\rho_d=O(p)$ for even $r$, and for odd $r$,
$\rho_d/p^2\equiv cJ_*/h_{d-1}$, $\rho_m\equiv\Pi/J_*$ with $J_*=\Pi+h_d/c$. Thus $1+pu-\rho_i$ is a Gauss unit even at $i=m$ since $1-\Pi/J_*\ne0$ as a rational function. Subtract \eqref{row} from $x_i=y_{i-1}+(1+pu)l_i$, then use $y_i=x_{i-1}-pu l_i$. Writing $E_i$ for the right side of \eqref{row}, we solve
\[
l_i=(E_i-y_{i-1})/(1+pu-\rho_i),\qquad x_i=\rho_i l_i+E_i.
\]
For $1\le i<m$, $r-1-i\ge i+2$, and $y_i=x_{i-1}-pu l_i$ has order at least $i+1$. At $i=m$ the exponent $r-1-m$ drops to $m+1$ or $m$ respectively. Induction gives $l_i=O(p^i)$, $y_i=O(p^{i+1})$ through $i=m$, $x_i=O(p^{i+2})$ below $m$ and $x_m=O(p^m)$, improved to $O(p^{m+1})$ for even $r$.

Write $L_i=l_i/p^i\bmod p$ through $d$, $T=y_d/p^{d+1}\bmod p$, $P=x_d/p^{m+1}\bmod p$. By \eqref{row}, $x_i/p^{i+2}\equiv-\alpha_i L_i$ for $i<d$.
For $2\le i\le d$ the term $E_i$ in the formula for $l_i$ has order greater than $i$, so $L_i$ is the negative reduction of $y_{i-1}/p^i$. Consequently
\[
L_0=-1,\quad L_i=uL_{i-1}+\alpha_{i-2}L_{i-2}\ (2\le i\le d),\qquad T=-uL_d-\alpha_{d-1}L_{d-1}.
\]
The top terms of $T$ are $u^{d+1}-(q/2)u^d$. Indeed changing from $z=pu$ to $w=pu$ amounts to replacing $u$ by $u+O(p)$ coefficientwise, preserving leading reductions. In the even case $k=qp$, so $H/p\equiv-q/2$, $A/p\equiv q/2$ in $Y,X$ (the determinant $1+2z$ of the coordinate change is a unit). In the odd case $k=qp-1/2$ and $x_d+y_d=2tU$ with $2h_*/p\equiv-q/2$. Here $x_d=O(p^{m+1})$ drops out after division by $p^m$, and $t\equiv1$. In both cases $\deg L_d\le d$ by the leading form of $l$. If $\deg L_1>1$, the term $u^{d-1}L_1$ would violate this bound. Comparing the top terms of $T$ gives $L_1=q/2-u$, including $d=1$. All $L_i(0)$ and $T(0)$ are nonzero by recursion, and $\gcd(T,L_d)=1$.

\paragraph{Even case.} The top terms of $P$ are $u^{m+1}+(q/2)u^m$. Equation \eqref{row} at $u=0$ gives $P(0)\ne0$ since $\rho_m/p$ there is nonzero by the sign lemma. In this substitution the scaled denominator $P_{N+m-1}(1+pu)/p^{2m}$ has nonzero constant reduction. The right side of \eqref{row} vanishes at $u=0$ and $L_m(0)\ne0$. The determinant yields $b_m=O(p^{m+2})$ and, with $B_*=b_m/(\alpha_m p^{m+2})\bmod p$,
\[
PT-\alpha_m L_dB_*=u^r .
\]
The two top terms and $P\equiv u^r/T\bmod L_d$ specify $P$ uniquely over $\Q$ and after reduction at all large primes. Thus the identity holds over $\Q$ by polynomial division. The leading form of $b$ makes $B_*$ monic of degree $d$, and $B_*(0)\ne0$. Set $X_*=P$.

\subsection{The extra central step for odd orders}
Here $m=d+1$, $q=2m$ and $r=2m+1$. It is important that we work over the rational function field in $u$. The polynomial $J_*=\Pi+h_d/c$ is nonzero, but we never need to invert its value at zero. In \eqref{row} at $i=d$, the denominator on the right divided by $p^{2d}$ reduces to $h_{d-1}/c$. The polynomial at $pu$ in its numerator divided by $p^{d-1}$ reduces to $P_{d-1}$. Since $r+d-1-2d=m+1$ and $\rho_dl_d$ has order at least $d+2=m+1$, both terms survive. We obtain
\begin{equation}\label{oddP}
 P=\frac{c}{h_{d-1}}\left(J_*L_d+u^rP_{d-1}\right).
\end{equation}
To show that the next entry is the reduction of a fixed rational polynomial, put $L_{d+1}=-T$ and $W_i=P_iL_i-P_{i-1}L_{i+1}$ for $1\le i\le d$. We have $P_1=u$ and $L_2=uL_1+\alpha_0L_0$ even if $d=1$. Hence $W_1=\alpha_0=h_0/c$. For $2\le i\le d$, substitution of the two recurrences gives
\[
W_i=(uP_{i-1}+\alpha_{i-1}P_{i-2})L_i
-P_{i-1}(uL_i+\alpha_{i-1}L_{i-1})=-\alpha_{i-1}W_{i-1}.
\]
It follows that
\[
P_dL_d+P_{d-1}T=h_{d-1}/c,\qquad
PT-u^r=\frac{cL_d}{h_{d-1}}(J_*T-u^rP_d)
\]
by \eqref{oddP}. Thus divisibility holds over $\Q$ before reduction.
Let $M$ denote the reduction of $l_m/p^m$. Since $b_d=a_{N+d}l_m$, dividing $x_dy_d-b_dl_d=w^r$ by $p^r$ yields $PT-\alpha_dL_dM=u^r$. We therefore use the rational representatives
\[
M=\frac{c(J_*T-u^rP_d)}{\alpha_d h_{d-1}},\quad X_*=T+M,\quad Y_*=P-uM .
\]
Indeed $x_m=y_d+(1+pu)l_m$ and $y_m=x_d-pu l_m$. Dividing by $p^m,p^{m+1}$ respectively gives $X_*,Y_*$. Furthermore
\[
b_m=(1+pu)x_d+a_{N+d}l_d-pu x_m.
\]
The three terms have orders at least $m+1,2+d,m+1$ respectively. Reduction after division by $p^{m+1}$ and the determinant at $m$ give, with $B_*=b_m/(\alpha_m p^{m+1})\bmod p$,
\[
\alpha_m B_*=P+\alpha_d L_d-uX_*,\qquad X_*Y_*-\alpha_m B_*M=u^r.
\]
The last determinant can also be checked over $\Q$ by substituting $Y_*=P-uM$ and cancelling the two terms $uX_*M$. The leading form of $\mathfrak b$ at $k=qp+1/2$ gives monicity of $B_*$ and degree $d$. All identities between the fixed representatives follow over $\Q$, since each coefficient of a difference reducing to zero at all sufficiently large primes is zero. Finally
\[
 M(0)=-cJ_*(0)T(0)/h_d,\qquad P(0)=cJ_*(0)L_d(0)/h_{d-1}.
\]
Using $cJ_*(0)=c\Pi(0)+h_d$ gives
$X_*(0)=-c\Pi(0)T(0)/h_d$ and $B_*(0)=c\Pi(0)L_d(0)/(\alpha_m h_{d-1})$, both nonzero.

\subsection{The initial pair in both cases}
Using \eqref{norm} and \eqref{step}, $l_{m+1}/p^d,x_{m+1}/p^d$ reduce to $B_*$, while $y_{m+1}/p^{d+1}$ reduces to $X_*-uB_*$. The same holds for $b_{m+1}/p^{d+1}$ by $b=(xy-w^r)/l$ since $r-d>d+1$. Dividing $b_{m+1}$ by $a_{N+m+1}$ now lowers the order by one. The resulting $l_{m+2}/p^d$ reduces to $C_*$ below. In the formula for $b_{m+2}$ both $a_{N+m+1}l_{m+1}$ and $pu x_{m+2}$ disappear after division by $p^d$, leaving $B_*$. Thus at $n_0=N+m+2$,
\[
p^{-d}M_{n_0}(pu)\equiv\begin{pmatrix}C_*&B_*\\C_*&B_*\end{pmatrix},
\qquad C_*=(X_*-uB_*)/\alpha_{m+1}.
\]
The leading coefficient $\eta$ of $C_*$ is 3 for even $r$ and 2 for odd $r$ by the form of $l$. Define $D_0=C_*/\eta$, $F_0=B_*$. Both are monic of degree $d$ over $\Q$, with nonzero constants. Any common root annihilates $X_*,B_*$ and thus $u^r$ by the respective determinant, which is impossible.

For illustration, the first pairs in the two parity classes are
\[
\begin{array}{c|cc}
r&D_0&F_0\\ \hline
4&u+33/56&u+6/11\\[2pt]
5&u-1079/27720&u-42/1079
\end{array}
\]
For $r=4$, $L_1=3/2-u$, $T=u^2-3u/2+1$ and $P=u^2+3u/2+9/16$. In this case $\alpha_1=11/16$ and $\alpha_2=7/22$, so $B_*=(PT-u^4)/(\alpha_1L_1)$ and $D_0=(P-uB_*)/(3\alpha_2)$. For $r=5$ one uses \eqref{oddP} with $d=1$ and $P_0=1$.

\section{Formal dynamics and regularity at infinity}
Set $w=\eps u$, $a=a_n$, and write $\X=AR,\Y=HS$. For even $r$ put
\[
(\X,\Y)=\eps^{-d}(X,Y),\quad
(l,b)=\eps^d((2k-1)D,(2k+1)aF),\quad\beta=AH/(4k^2-1).
\]
For odd $r$ put
\[
(\X,\Y)=\eps^{-d}(U+V,U-V),\quad
(\ell,\mathfrak b)=\eps^d((k-1/2)D,(k+1/2)aF),\quad\beta=AH/(k^2-1/4).
\]
Here $D,F$ are monic of degree $d$. At $n_0$ we have $k=qp+\kappa$, $\kappa=2$ or $5/2$ respectively, and $\sigma=-1$ in the odd case. The preceding reduction at $\eps=p$ gives $(D,R,F,S,a)\equiv(D_0,D_0,F_0,F_0,\beta(\kappa))$ with $\beta(\kappa)=1/5$ or $1/3$. This follows by the unit change to $w=pu$ and comparison of leading coefficients in the right column.
More explicitly, at the initial point $A=\eta$, $H=1$ after reduction. For even orders the highest coefficient in the right column gives $(2\kappa+1)a\equiv1$, and for odd orders it gives $(\kappa+1/2)a\equiv1$. In the odd case $n_0+d=qp-1$ is odd. This fixes the alternating sign on every subsequent step independently of $p$.

Write $\theta=a/\beta$. The determinants become, respectively,
\begin{align}
RS-\eps u(AR-HS)^2/(AH)-\eps^2u^r/(AH)&=\theta DF,\label{ev}\\
RS+\eps u(AR+HS)^2/(AH)-\eps^3u^r/(AH)&=(1+4\eps u)\theta DF.\label{od}
\end{align}
For even $r$, $\X,\Y$ start with $\eps u^{d+1}+Au^d,\eps u^{d+1}+Hu^d$. For odd $r$ write
\[
(\X+\Y)/2=\eps u^m/2+h_*u^d+\sum_{i=1}^d b_i u^{d-i},\quad
(\X-\Y)/2=k\eps u^m+vu^d+\sum_{i=1}^d c_i u^{d-i}.
\]
Evaluation at $w=-1/4$ gives $v=v_*-\sum_{i=1}^d(-4\eps)^i c_i$. Thus the coefficients at degrees $\ge d$ are prescribed by lower orders in $\eps$. Coefficient comparison at $u^{2d}$ in \eqref{ev} and at $w^{2m-1}$ in the unscaled odd determinant yields
\[
\frac{a-\beta}{k\eps}=
\begin{cases}
-\dfrac{[u^{d-1}]\X}{k(2k+1)}+\dfrac{[u^{d-1}]\Y}{k(2k-1)},&r\text{ even},\\[4pt]
\dfrac{4b_1-2k(v-v_*)/\eps}{k(4k^2-1)},&r\text{ odd}.
\end{cases}\tag{*}
\]
Here $4h_*^2+h_*-2kv_*=4AH$ since $(4v_*-k)^2=1/4$.

\paragraph{Local solution.}
For coprime $D,F$ the branch with $(R,S,\theta)=(D,F,1)$ at $\eps=0$ is unique. At each positive order the equations through degree $2d$ act on the new unknowns by
\[
(f,g,c_*)\longmapsto Ff+Dg-c_*DF,\quad \deg f,\deg g<d.
\]
The top coefficient in the kernel forces $c_*=0$ and reduction modulo $D,F$ forces $f=g=0$. Both dimensions equal $2d+1$. The top two degrees $r,r-1$ agree identically by Section~\ref{matrix}. In the odd case the sole possible residual term is a multiple of $u^{2m-1}$. After solving in all orders, evaluate at $u=-1/(4\eps)$ in the Laurent series field, legitimate because the degree in $u$ is bounded. The residual vanishes by $-V(-1/4)^2=(-1/4)^r$.

\paragraph{The exact step.}
In both cases $D'=F$. For even $r$, $(\X',\Y')=(\Y+(2k+1)F,\X)$, while for odd $r$, putting $g=k+1/2$,
$(\X',\Y')=(\Y+(1+2\eps u)gF,\X-2\eps ugF)$, with $A'=H+g,H'=A$. Define $L_-=2k-1,L_+=2k+1$ for even $r$ and $L_-=k-1/2,L_+=g$ for odd $r$. Direct substitution in \eqref{step} gives the scaled new upper right polynomial
\[
B'=aL_-D+
\begin{cases}
\X+2\eps u(\X-\Y)-\eps u L_+F,&r\text{ even},\\
\X-\eps u L_+F,&r\text{ odd}.
\end{cases}
\]
This is $b'/\eps^d$ or $\mathfrak b'/\eps^d$, respectively. The coefficient of $u^{d+1}$ cancels: after removing $\eps$ it is $1+2(A-H)-(2k+1)=0$ in the even case and $1/2+k-g=0$ in the odd case. Normalize by $a'=[u^d]B'/L_+(k+1)$ and $F'=B'/[u^d]B'$. To verify that this normalization is defined without assuming $a'\ne0$, set $\eps=0$ in the unnormalized expression. It gives $B'=(\beta L_-+A)D$. In either parity $\beta L_-=AH/L_+$, $A'=H+L_+$ and $H'=A$. Consequently $\beta L_-+A=A'H'/L_+=\beta(k+1)L_+(k+1)$, using the next sign in odd order. Thus $a'=\beta(k+1)$ and $F'=D$ at order zero. This proves admissibility at every $k=\kappa+j$, $j\ge0$, since $\beta$ is positive. The determinant and leading data are preserved by the step, so the new solution lies on the same branch.

\paragraph{Regularity in all orders.}
Put $\tau=1/k$ and work in the local ring of rational functions of $\tau$ and the coefficients of $D,F$ regular at $(0,D_0,F_0)$ and likewise at the swapped pair. In this ring $\tau^2 A,\tau^2 H,\tau^2\beta,\tau L_-$ are units. In particular $A/H,H/A,1/(AH)$ are regular. In the odd case the extra terms in $v/A,v/H$ at each order involve only earlier coefficients of $R,S$ times regular ratios, since $2c_i=[u^{d-i}](AR-HS)$. The operator above has unit determinant at each pair, independently of $\tau$. Induction puts every coefficient of $R,S,\theta$ in the local ring. In particular $\tau^2a$ is a unit as a formal series, with constant term at $\tau=0$ equal to $1/16$.

Now multiply $B'$ by $\tau^3$. The term $\tau^3aL_-D$ is a unit times $D$. Every other term belongs to the ideal $(\tau)$ since $\tau^2\X,\tau^2\Y,\tau L_+$ are regular. Dividing by the leading coefficient thus gives
\[
F'=D+\tau\,\mathcal E(\tau,\eps,D,F),\qquad \mathcal E\in\eps\,\mathcal O[[\eps]][u],
\]
where $\mathcal O$ denotes the local ring. The factor $\eps$ follows from the exact zero-order swap for every $k$. Coordinate differentiation preserves this ring and the factor $\tau$, since it only raises powers of unit denominators. This proves the required order estimate for every fixed Taylor coefficient and every fixed coordinate derivative. It requires no analytic convergence in $\eps$.

\paragraph{First variation.}
Keep $D,F,k$ fixed. Put $\xi=1$ for even $r$ and $\xi=-1$ for odd $r$. Modulo $D$ the determinant at first order gives $[\eps]\X\equiv\xi uHF$ after cancelling the invertible $HF$. At the next step, modulo $(F',\eps^2)$, we have $\Y'\equiv\xi\eps u A'F$. Indeed $\X'$ is invertible modulo $(F',\eps)$ since it reduces to $A'F$ modulo $D$. One can therefore solve for $\Y'$ in the determinant to first order in the quotient by the monic $F'$. Write $F'=D+\eps Z+O(\eps^2)$. Subtract $AF'$ from $\Y'$ before reducing the first coefficient modulo $D$. The difference $\Y'-AF'$ has zero constant term in $\eps$ as a polynomial. If an expression $\eps P$ is zero modulo $(F',\eps^2)$, then $P\bmod\eps$ vanishes modulo $D$. This follows by monic division, as the quotient by $F'$ is free over the coefficient ring. Applying this observation after subtraction gives
\[
AZ\equiv(\xi H-(1-\xi)L_+-\xi A')uF=-L_+uF\pmod D.
\]
As $\deg Z<d$, $Z=-(L_+/A)\rem(uF,D)$. Both ratios $L_+/A$ start with $4/k$. In (*) the zero-order term as $k\to\infty$ is $-\Delta/4$, $\Delta=[u^{d-1}](D-F)$: for odd $r$ use $(v-v_*)/\eps=4c_1+O(\eps)$ and $c_1=k^2\Delta/8+O(k)$ at order zero. Higher coefficients in (*) are regular at infinity by the same bounds.

\section{The two-step map and its formal flow}
Start at $k=\kappa+q\eps$. Let $Z_j=(D_j,F_j)$ after $2j$ steps, using $Z_0$ for the starting pair, which may vary along an arc with constant term $(D_0,F_0)$. The first step sends $(D,F)$ to $(F,D-\eps(L_+/A)\rem(uF,D))+O(\eps^2)$. At the next step the zero-order pair is interchanged, and the second remainder is $\rem(uD,F)$. Both prefactors are $2/j+O(j^{-2})$ as $j\to\infty$. Composing the two steps just proved gives
\[
Z_{j+1}=Z_j+\eps\left(\frac2j\mathcal V(Z_j)+O(j^{-2})\right)
+\sum_{i\ge2}\eps^i W_i(j,Z_j),\qquad W_i=O(j^{-1}),
\]
where $\mathcal V(D,F)=(-\rem(uF,D),-\rem(uD,F))$. These are rational coefficient estimates at infinity, also for coordinate derivatives. Indeed $\tau=(2j+\kappa+q\eps)^{-1}$ has coefficients of order $O(1/j)$ or smaller and the zero-order two-step map is the identity for every $k$.

Consider the formal flow $\dot Z=2\mathcal V(Z)$ in $\lambda$ from $(D_0,F_0)$. Monic division gives
\[
\dot D=2u(D-F)-2\Delta D,\qquad \dot F=2u(F-D)+2\Delta F.
\]
Write $S_i,T_i$ for coefficients of $u^{d-i}$ in $D+F,D-F$. Then
$\dot S_i=-2\Delta T_i$, $\dot T_i=4T_{i+1}-2\Delta S_i$. If $\Delta=T_1$ were polynomial in $\lambda$, integration of the first identity and then the second identity would give polynomiality of $S_1,T_2$, and successively of all coefficients. But the constant term $d_d$ of $D$ satisfies $\dot d_d=-2\Delta d_d$ with $d_d(0)\ne0$. Comparing degrees forces $\Delta=0$. The equations force all $T_i=0$, impossible since $D_0,F_0$ are coprime of positive degree. Thus $[\lambda^v]\Delta$ is nonzero for unbounded $v$.

\section{From a recurrence to a single formal arc}
\subsection{Fixing an arithmetic progression}
Suppose there is a recurrence on one progression. Passing to every second term preserves P-recursiveness: successive shifts lie in a finite-dimensional span over the index rational functions, and one can restrict a dependence of even shifts to the chosen parity. We may therefore suppose its step $h$ is even. On this progression $\beta$ is a single rational function of $n$. Adjoining $1$ to the span and rescaling shows that $b_n^*=(a_n-\beta)/k$ satisfies $\sum_i p_i(n)b^*_{n+hi}=0$ on the tail of a residue class $e\bmod h$ with some nonzero polynomial tuple.
For the change of index, a polynomial in the progression variable becomes a polynomial in $(n-e)/h$. Clearing constant denominators gives the displayed form of the recurrence. Also $\beta$ on this residue class uses the fixed parity of $n$ in the odd case. No rationality of the complex coefficients $p_i$ is required.

Write $n_0=qp+\nu$, $\nu=-q+m+2$. Choose infinitely many primes in a single class $p_0\bmod h$ and $0\le j_0<h$ with $qp_0+\nu+j_0\equiv e\bmod h$. Discard finitely many primes so the recurrence holds simultaneously at all $n_0+j_0+hN'$ for $N'\ge0$. All initial indices are integers and $k=n_0+r/2=qp+\kappa$. The parameters $D,F,R,S$ stand for their finite coefficient lists, including the prescribed top entries. The branch $w=pu$ at zero is used only for reduction. The actual lists come from polynomials in $w$ by exact scaling, so they are rational.

\subsection{The point in the special fiber}
Take the complex affine Zariski closure of the rational initial points $(\eps,D,F,R,S,a)$ at $n_0$, $\eps=p$. It contains
$o=(0,D_0,F_0,D_0,F_0,\beta(\kappa))$. Indeed every rational polynomial vanishing at those points has value at $o$ divisible by infinitely many primes. For complex polynomials expand the finite tuple of coefficients in a basis of its rational span.
In detail, if $P=\sum_i\omega_i P_i$ with the $\omega_i$ linearly independent over $\Q$ and the $P_i$ rational, then every $P_i$ vanishes at each rational initial point. For all sufficiently large chosen $p$, each of its inputs is $p$-integral with the stated reduction at $o$. Consequently $P_i(o)\in p\mathbb Z_p$ for infinitely many primes, which forces the fixed rational number $P_i(o)$ to be zero. In particular $P(o)=0$. This argument uses only the first reduction at each prime.

\subsection{Construction of the arc}
Let $\mathcal Z$ be this closure. No irreducible component of $\mathcal Z$ is contained in $\eps=0$. Indeed the complement of the other components in such a component would be a nonempty relatively open subset of $\mathcal Z$ missing every initial point. Pick an irreducible component $V$ through $o$. Its dimension $s$ is positive since $\eps(o)=0$ and $\eps$ is not identically zero on $V$.

By Noether normalization there is a finite surjection $\pi:V\to\mathbb A^s$. The image of $V\cap\{\eps=0\}$ is closed of dimension at most $s-1$. Choose a line through $\pi(o)$ containing a point outside that image. Its inverse image is cut out on $V$ by $s-1$ equations. By the height theorem an irreducible component of this inverse image through $o$ has dimension at least one. Finiteness gives dimension at most one, and its image is the entire line. We have thus obtained an irreducible curve through $o$ on which $\eps$ is nonconstant.

Normalize the curve and take a point above $o$. In the completed local ring $\mathbb C[[s_1]]$ there, write $\eps=s_1^b U(s_1)$ with $b\ge1$ and $U(0)\ne0$. A formal $b$th root of $U$ exists in characteristic zero over $\mathbb C$. Changing parameter to $t=s_1 U(s_1)^{1/b}$ gives a single formal arc on $\mathcal Z$ with $\eps=t^b$. Here and below $t$ denotes the arc parameter, independent of the earlier matrix coordinate.

\subsection{Transport of all the identities}

For each fixed $N'$ use the exact polynomial step and the leading-coefficient normalization, not division by $\eps$. At $o$ each finite iterate only swaps the pair and has $a=\beta(\kappa+j)\ne0$ at step $j$. At an actual initial point the same normalization is defined at every step by positivity of the original $a_n$. Thus every recurrence at $n_0+j_0+hN'$ is a rational identity on the chosen points with denominators nonzero both there and at $o$. After clearing denominators every recurrence identity holds throughout the closure and hence on this same arc. The determinant and leading identities extend in the same way. The uniqueness argument for the local branch works after substitution of the varying $D,F,k$ along the arc: the first potential difference is killed by the same invertible operator. Thus (*) makes $Y_{N'}=b^*_{qt^b+\nu+j_0+hN'}/t^b$ well-defined, where the subscript denotes evaluation by formal iteration.
To emphasize the order of operations, the identity extended to the closure is the one for $b^*$, before division by $t^b$. On the arc the reconstructed numerator $a-\beta$ is divisible by $\eps$ by (*). Dividing the identity by $t^b$ in the integral domain $\mathbb C[[t]]$ therefore gives
\begin{equation}\label{arcid}
\sum_i p_i(qt^b+\nu+j_0+hN')Y_{N'+i}(t)=0\qquad(N'\ge0).
\end{equation}
There is no choice of a new arc as $N'$ changes. All the cleared polynomial identities hold on the same closed set. We do not assert a uniform $p$-adic bound on the denominators for arbitrarily many steps.

\section{The logarithmic obstruction}
\subsection{Leading logarithms}
For fixed $s$ we have full asymptotic expansions
\[
[t^s]Z_j\sim\sum_{i\ge0}j^{-i}Q_{s,i}(\log j),\qquad
\deg Q_{s,0}\le\lfloor s/b\rfloor .
\]
Indeed the increment at order $s$ uses only orders $\le s-b$ and has rational multipliers starting at $1/j$ or smaller. Orders below $b$ are constant. A term $j^{-1}P(\log j)$ integrates $P$ in the logarithm. At lower powers subtract successive differences of $j^{-i}Q(\log j)$ with leading term $j^{-i-1}(Q'-iQ)$, an invertible polynomial operator for $i>0$. A remainder $O(j^{-M-2}(1+\log j)^C)$ sums on a tail to $O(j^{-M-1}(1+\log j)^C)$ for arbitrary fixed $M$. This proves the expansion by induction, since products add degree bounds and summation increases the degree at order zero by at most one.
For the degree bound, expand the rational multipliers in the coordinates around the constant pair. Only finitely many Taylor terms can contribute to a fixed coefficient of $t$. A product with indices $s_1,\ldots,s_a$ contributes at power $j^0$ at most $\sum_i\lfloor s_i/b\rfloor$ logarithms before the factor $1/j$ and summation. In the increment $\sum_i s_i\le s-b$. Terms of order $j^{-2}$ or smaller contribute only an integration constant at power $j^0$, regardless of the degree of their logarithmic factors.

At $s=bv$ with $v\ge1$ only $2\eps\mathcal V/j$ can contribute the highest logarithm. For indices summing to $b(v-1)$ the sum of their floors after division by $b$ equals $v-1$ only if every index is divisible by $b$. Consequently $[L^v]Q_{bv,0}(L)=[\lambda^v]Z(\lambda)$, by exactly the flow recursion including the divisor $v$ from integration. Equivalently, writing $C_v=[L^v]Q_{bv,0}(L)$, coefficient comparison yields
\[
 C_0=(D_0,F_0),\qquad v C_v=2[\lambda^{v-1}]\mathcal V\left(\sum_{i=0}^{v-1}C_i\lambda^i\right).
\]
Higher coefficients of the initial arc do not enter. Equation (*) and the extra swap for odd $j_0$ give the coefficient of $(N')^0(\log N')^v$ in $[t^{bv}]Y_{N'}$ as
\[
\frac{(-1)^{j_0+1}}4[\lambda^v]\Delta(\lambda).
\]
Indeed $j=\lfloor j_0/2\rfloor+hN'/2$ preserves the leading logarithm and every positive explicit power of $\eps$ lowers its possible degree.

\subsection{A common degree bound from the recurrence}
Let $x=N'+(qt^b+\nu+j_0)/h$ and $E$ shift $N'$ by one. By \eqref{arcid} the operator $\sum_i p_i(hx)E^i=\sum_l R_l(x)(E-1)^l$ annihilates $Y$. The polynomials $R_l$ are independent of $t$. Set
\[
d_*=\max_{R_l\ne0}(\deg R_l-l),\qquad
I_*(s)=\sum_{\deg R_l-l=d_*}\operatorname{lc}(R_l)\prod_{i=0}^{l-1}(s-i).
\]
Distinct degrees imply $I_*\ne0$. If $Q(L,t)$ is the order-zero part of the expansion of $Y$, comparison at $(N')^{d_*}$ gives $I_*(\partial_L)Q=0$. Indeed the $l$th difference of $(N')^{-j}P(\log N')$ starts at most at power $-j-l$ with polynomial $\prod_{i=0}^{l-1}(\partial_L-j-i)P$. Only $j=0$ contributes, and the shift in $x$ does not affect leading coefficients. Comparison is coefficientwise in $t$. Concretely, if $I_*(s)=s^aJ(s)$ with $J(0)\ne0$, then $J(\partial_L)$ is upper triangular in the ordered monomial basis with nonzero diagonal on every bounded-degree space. Thus each coefficient of $Q$ in $t$ is killed by $\partial_L^a$. The multiplicity of zero of $I_*$ bounds all logarithmic degrees strictly from above, since the remaining differential operator is invertible on each space of bounded-degree polynomials. This contradicts the unbounded degrees just obtained and proves the theorem. \hfill$\square$

\appendix
\section{Finite certificate for the sign lemma}\label{certificate}
All tests below use exact rational arithmetic. They are included so the finite verification can be reproduced using only the article. Put $\operatorname{bin}(n,i)=n!/(i!(n-i)!)$. Each sum over an empty range is zero. The Bernoulli recurrence is triangular, and the second recurrence computes the coefficients of the reciprocal even series by multiplication. The following is mathematical pseudocode.
\begin{quote}\small
Initialize $B_0=1$ and both failure counters to zero.\\
For $j=1,\ldots,302$ set
$B_j=-(\sum_{i=0}^{j-1}\operatorname{bin}(j+1,i) B_i)/(j+1)$.\\
For each integer $q=3,\ldots,300$ perform the following steps.
\begin{enumerate}
\item Set $m=\lfloor q/2\rfloor$, $v_0=1$.
\item For $1\le j\le m+1$ set $c_j=\operatorname{bin}(q-1+2j,2j)(2^{1-2j}-1)B_{2j}$.
\item For $s=1,\ldots,m+1$ in increasing order set $v_s=-\sum_{j=1}^s c_jv_{s-j}$.
\item Increment the first counter if $(-1)^{m+1}v_{m+1}\ge0$.
\item For even $q$ only, increment the second counter if $(-1)^m\sum_{j=0}^m 2^{2j-q}v_j\ge0$.
\end{enumerate}
\end{quote}
The two counters are zero after 298 and 149 comparisons respectively. As initial checks, $q=3$ gives $v_2=-3/16$ and $q=4$ gives $v_2=-47/144$.
For the rational bounds in the large-$q$ argument, start $w_0=1$ and iterate
\[
 w_j=w_{j-1}(301+2j-2)(301+2j-1)/301^2 \quad (1\le j\le50).
\]
Then $2\sum_{j=1}^{50}(w_j-1)2^{-j}+10(4/5)^{51}+2^{-49}<73/1000$.
For the fifteen product tests start $P_0=1$ and iterate
$P_j=P_{j-1}602^2/((603-2j)(602-2j))$. In each case $200(P_j-1)<2^j$. The last exponential bound follows by squaring and checking $(8/(68/25)^2)^{301}>40000$.

\paragraph{Use of AI.} OpenAI's ChatGPT was used extensively in developing the proof, carrying out computational checks and drafting the manuscript. These checks do not constitute formal verification or independent peer review.

\end{document}